\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor,booktabs,enumitem}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{d_{\mathrm{TV}}}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\T}{\mathbb T}

\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\supp}{\operatorname{supp}}

\DeclareMathOperator{\dist}{dist}

\title{Poisson genericity of self-similar measures in independent bases}
\author{Pei-Sen Li\textsuperscript{1} and Junqiang Zhang\textsuperscript{2}\\[0.4em]
  {\small\textsuperscript{1}School of Mathematics and Statistics, Beijing Institute of Technology, Beijing, China}\\
  {\small\href{mailto:peisenli@bit.edu.cn}{\nolinkurl{peisenli@bit.edu.cn}}}\\[0.25em]
  {\small\textsuperscript{2}School of Science, China University of Mining and Technology-Beijing, Beijing, China}\\
  {\small\href{mailto:jqzhang@cumtb.edu.cn}{\nolinkurl{jqzhang@cumtb.edu.cn}}}}
\date{}
\hypersetup{pdftitle={Poisson genericity of self-similar measures in independent bases}, pdfauthor={Pei-Sen Li and Junqiang Zhang}}
\begin{document}
\maketitle
\begin{abstract}
Let $\mu$ be a nondegenerate self-similar probability measure on the
line with contraction ratios $q^{-s_i}$, where $q\ge2$ is an integer
and the $s_i$ are positive rationals. For $\mu$-almost every $x$ and
every integer base $b$ multiplicatively independent of $q$, the occurrence
times of a uniformly chosen length-$k$ word in the base-$b$ expansion
of $x$, rescaled by $b^{-k}$, form a point process that converges in
distribution to a unit-rate Poisson point process as $k\to\infty$.
In particular, $x$ is Poisson generic in every such base. For counts
in finitely many disjoint bounded intervals, the total variation error
decays exponentially in $k$. The similarities may overlap, with arbitrary
translations and positive weights. A number with independent uniform
ternary digits in $\{0,1\}$ is therefore almost surely Poisson generic
in base two, answering a question posed at CIRM. The proof estimates the conditional
mean count in a block and the contribution of pairs of occurrences in
the same block. For the latter estimate we control Fourier frequencies
of exponential size in the block length outside a common exceptional set.
\end{abstract}

\section{Introduction and main results}

A real number is normal in an integer base $b\ge2$ if every finite word of
length $k$ occurs in its base-$b$ expansion with asymptotic frequency
$b^{-k}$, matching the law of large numbers for independent uniform digits.
Borel \cite{Borel1909} proved that Lebesgue-almost every real number is
normal in every integer base. Although every point of the middle-thirds
Cantor set has a ternary expansion omitting the digit~$1$, Cassels
\cite{Cassels1959} and Schmidt \cite{Schmidt1960} showed that the
middle-thirds Cantor measure is supported on numbers normal in every base
not a power of~$3$. More generally, Hochman and Shmerkin \cite{HS2015}
established pointwise normality for broad classes of fractal measures via
scenery distributions, and Algom, Baker and Shmerkin \cite{ABS2022} proved
pointwise normality for self-similar measures without separation whenever
some contraction ratio is multiplicatively independent of the base.

Normality concerns the frequency of each fixed word. For $t>0$, count
the occurrences of each word of length $k$ among the first
$\lfloor tb^k\rfloor$ starting positions. The mean count over the $b^k$
words tends to $t$. Poisson genericity requires the empirical distribution
of the counts to converge to $\Pois(t)$ for every $t>0$.
Motivated by his work with Zaharescu on lacunary sequences \cite{RZ2002},
Rudnick introduced this property under the name \emph{supernormality}
\cite[Introduction, footnote~1]{ABM}. It is strictly stronger than
normality \cite{BSH}.
Peres and Weiss proved that for Lebesgue-almost every $x$, the rescaled
occurrence times of a uniformly chosen length-$k$ word converge in
distribution to a unit-rate Poisson point process
\cite[Theorem~1 and Corollary~1]{ABM}.

For shift-invariant exponentially $\psi$-mixing measures, the measure
determines both the test-word law and the time scale \cite{ABCM}.
Hochman and Paviato \cite[Theorem~1.1 and Remark~1.2]{HP2026} proved
Poisson genericity for non-stationary product measures when the marginal
bias decays sufficiently fast.

One motivation for this paper is a problem posed at CIRM in 2025
\cite{CIRM}. If the ternary digits of a number are chosen independently
and uniformly from $\{0,1\}$, is the number almost surely Poisson generic
in base~$2$? The difficulty is that the digits in the new base need no
longer be independent or stationary.

We answer this question affirmatively. More generally, for nondegenerate
self-similar measures with contraction ratios $q^{-s_i}$, where $q\ge2$ is an integer
and the $s_i$ are positive rationals, we prove the Poisson point-process
limit in every base multiplicatively independent of $q$. We also obtain
exponential rates in total variation for the joint counts in finitely
many disjoint bounded intervals.

\subsection{Main results}

Fix an integer $b\ge2$ and let $\Omega_b=\{0,\ldots,b-1\}$. Number the
digits of a word $\omega=\omega_1\cdots\omega_m$ from $1$ and write
$\omega[\ell,r]=\omega_\ell\cdots\omega_r$ and
$\omega[\ell,r)=\omega_\ell\cdots\omega_{r-1}$. For $x\in\mathbb R$, apply
the same notation to the base-$b$ expansion of its fractional part $\{x\}$,
using the terminating expansion when there are two. For $j,k\ge1$ and
$\omega\in\Omega_b^k$, put $I_j(x,\omega)=\ind_{\{x[j,j+k)=\omega\}}$, and
for $t>0$ and $r\in\mathbb Z_{\ge0}$ define
\[
 Z^t_{r,k}(x)=\frac{1}{b^k}
 \#\left\{\omega\in\Omega_b^k:\sum_{1\le j\le tb^k}I_j(x,\omega)=r\right\}.
\]

\begin{definition}[Poisson genericity]\label{def:poisson-genericity}
A number $x\in\mathbb R$ is \emph{Poisson generic in base $b$} if
\[
 \lim_{k\to\infty}Z^t_{r,k}(x)=e^{-t}\frac{t^r}{r!}
 \qquad(t>0,\ r=0,1,\ldots).
\]
\end{definition}

Let $W_k$ be uniformly distributed on $\Omega_b^k$ and write
$\xrightarrow{\rm d}$ for convergence in distribution.
Definition~\ref{def:poisson-genericity} is equivalent to
$\sum_{1\le j\le tb^k}I_j(x,W_k)\xrightarrow{\rm d}\Pois(t)$ for every
$t>0$. Placing an occurrence starting at digit $j+1$ at rescaled time
$jb^{-k}$ gives, for fixed $x$, the random point measure on $[0,\infty)$,
\begin{equation}\label{eq:word-process}
 \Xi_{k,x}^{(b)}=\sum_{j\ge0}I_{j+1}(x,W_k)\,\delta_{j b^{-k}},
\end{equation}
where $\delta_s$ denotes the unit mass at $s$. We equip the space of
locally finite point measures on $[0,\infty)$ with the vague topology
($\xi_n\to\xi$ if and only if $\int f\,\dd\xi_n\to\int f\,\dd\xi$ for
every $f\in C_c([0,\infty))$), and let $\Pi$ be a unit-rate Poisson point
process on $[0,\infty)$. Write $\cP_b^{\rm proc}$ for the set of
$x\in\mathbb R$ such that $\Xi_{k,x}^{(b)}\xrightarrow{\rm d}\Pi$ as
$k\to\infty$, where the law is taken over $W_k$. Thus Peres and Weiss
proved that $\cP_b^{\rm proc}$ has full Lebesgue measure for every
$b\ge2$ \cite[Theorem~1 and Corollary~1]{ABM}.

Fix an integer $q\ge2$ and let $\mu$ be the self-similar probability
measure on $\mathbb R$ given by
\[
 \mu=\sum_i p_i(S_i)_*\mu,\qquad
 S_i(x)=q^{-s_i}x+a_i,\qquad s_i\in\mathbb Q_{>0},\quad a_i\in\mathbb R,
\]
for finitely many maps with positive probability weights $p_i$, assuming
that $\supp\mu$ contains at least two points. No separation condition is
imposed. Two integers $b,q\ge2$ are \emph{multiplicatively independent} if
$\log b/\log q\notin\mathbb Q$.

\begin{theorem}\label{thm:main}
For $\mu$-almost every $x$, simultaneously for all integer bases $b\ge2$
multiplicatively independent of $q$,
\[
 \Xi_{k,x}^{(b)}\xrightarrow[k\to\infty]{\rm d}\Pi
 \qquad\text{in the vague topology},
\]
where the law on the left is taken over $W_k$. Equivalently,
$\mu\bigl(\bigcap_b\cP_b^{\rm proc}\bigr)=1$, where the intersection runs
over all integers $b\ge2$ multiplicatively independent of $q$. In
particular, $\mu$-almost every $x$ is Poisson generic in every such base.
\end{theorem}

For the CIRM problem, take $X=\sum_{n\ge1}\varepsilon_n3^{-n}$ with
independent uniform digits $\varepsilon_n\in\{0,1\}$. Then $2X$ has
the usual middle-thirds Cantor law. Taking $q=3$ and $b=2$ in
Theorem~\ref{thm:main} gives $X\in\cP_2^{\rm proc}$ almost surely.
In particular, taking $t=1$ and $r=0$ gives
\[
 Z^1_{0,k}(X)=1-\frac{1}{2^k}\#\{X[j,j+k):1\le j\le 2^k\}
 \longrightarrow e^{-1}\qquad\text{almost surely}.
\]

Theorem~\ref{thm:main} accommodates overlaps, arbitrary translations and
weights, and unequal contraction ratios such as $1/3$ and $1/9$ in the same
system. It also applies to measures of arbitrarily small Hausdorff
dimension: for $m\ge2$, the base-$2^m$ Cantor measure with digits
$0,2^m-1$ and equal weights has dimension $1/m$ and satisfies the theorem
in base~$3$. Moreover, for any fixed affine map $f(x)=\lambda x+c$ with
$\lambda\ne0$, the conjugated similarities $f\circ S_i\circ f^{-1}$
generate $f_*\mu$ with the same contraction ratios and weights, so
Theorem~\ref{thm:main} also applies to $f(x)$ for $\mu$-almost every $x$
(with a full-measure set that may depend on $f$).

Multiplicative independence is necessary for a conclusion valid across this
class of measures. Indeed, if $b$ and $q$ are multiplicatively dependent,
then $b=a^u$ and $q=a^v$ for some integers $a\ge2$ and $u,v\ge1$. Taking
independent base-$a$ digits with a common distribution assigning positive
probability to every digit and probability $p_0\ne1/a$ to $0$, grouping
$v$ digits realizes the law as a self-similar measure with contraction
ratio $1/q$, whereas grouping $u$ digits shows that the frequency of $0$
in base $b$ is almost surely $p_0^u\ne1/b$. Since Poisson genericity
implies normality \cite{BSH}, the conclusion fails almost surely.

\subsection{Quantitative rates}

We obtain Theorem~\ref{thm:main} from two estimates for word counts.
The first holds for $\mu$-almost every $x$. The second concerns the
joint counts for several independent words after averaging over $x$.
Let $\mathcal J=(J_1,\ldots,J_d)$ consist of pairwise disjoint intervals
$J_u=[s_u,t_u)$ with $0\le s_u\le t_u<\infty$. Write $\cL$ for law
and $\TV$ for total variation distance. Put
\[
 Q_{k,x}^{b,\mathcal J}=\cL\big((\Xi_{k,x}^{(b)}(J_u))_{u=1}^d\big),
 \qquad
 \Pi_{\mathcal J}=\cL\big((\Pi(J_u))_{u=1}^d\big)
                 =\bigotimes_{u=1}^d\Pois(|J_u|).
\]
\begin{theorem}[Rates for word counts]\label{thm:rates}
For each base $b$ in Theorem~\ref{thm:main} there is a $\sigma>0$,
depending only on $b$ and $(S_i,p_i)$, such that the following holds
for each fixed $\lambda\ne0$ and $\mathcal J$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For each fixed $c\in\mathbb R$ and $\mu$-almost every $x$,
\[
 \TV(Q_{k,\lambda x+c}^{b,\mathcal J},\Pi_{\mathcal J})
   =O_{x,\sigma'}(b^{-\sigma' k})\qquad (0<\sigma'<\sigma/2).
\]
\item For each fixed $r\ge1$, sample $r$ independent uniform words
independently of $X\sim\mu$. Their joint count law satisfies
\[
 \sup_{c\in\mathbb R}\TV\!\left(
    \int (Q_{k,\lambda x+c}^{b,\mathcal J})^{\otimes r}\,\dd\mu(x),
    \Pi_{\mathcal J}^{\otimes r}\right)=O_r(b^{-\sigma k}).
\]
\end{enumerate}
\end{theorem}

Part~\textup{(ii)} gives an annealed bound for $r$ independent words that
is uniform in the translation parameter $c$. Applying it with $r=1$ and
$r=2$ controls the second moment of the total variation error and yields
the quenched almost-sure rate in part~\textup{(i)} via Borel--Cantelli.

\newpage
\subsection{An open problem}\label{sec:general}

For general contraction ratios, Algom, Baker and Shmerkin
\cite[Theorem~1.1]{ABS2022} proved that the hypothesis below suffices
for $\mu$-almost every $x$ to be normal in base~$b$. We ask whether it
also suffices for the Poisson point-process limit.

\begin{question}\label{q:general-contractions}
Let $\mu$ be a non-atomic self-similar probability measure on $\mathbb R$
generated by finitely many similarities $S_i(x)=r_ix+a_i$, $0<|r_i|<1$,
with positive weights. Fix an integer $b\ge2$. If
$\log|r_i|/\log b\notin\mathbb Q$ for some $i$, is it true that
\[
 \Xi_{k,x}^{(b)}\xrightarrow[k\to\infty]{\rm d}\Pi
 \qquad\text{for $\mu$-almost every $x$}\,?
\]
\end{question}

For a common negative ratio $-q^{-s}$, $s\in\mathbb Q_{>0}$, grouping the
symbols in pairs reduces Question~\ref{q:general-contractions} to
Theorem~\ref{thm:main}. For general ratios, our digit estimates may
lack a common integer base, and the number of possible scales at a
stopped prefix may be unbounded.

\subsection{Overview of the proof and organization}\label{sec:overview}

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:rates}\textup{(i)}
and Lemma~\ref{lem:process-identification}. To prove
Theorem~\ref{thm:rates}\textup{(ii)}, we use blocks of length $L$ separated
by gaps of length $g$. In block $v$ we retain a deterministic set $I_v'$
of positions and put $p_v=b^{-k}|I_v'|$. By Lemma~\ref{avg-prop-engine},
apart from the truncation error $\Gamma_k$ and $\sum_v p_v^2\ll Lb^{-k}$,
we need to control the deviation $\Delta_k$ of the conditional mean counts
from $p_v$ and the expected number $H_k$ of ordered pairs of hits in the
same block.

\medskip\noindent
\textit{Step 1.} Proposition~\ref{prop:local-global-trimming-probability}
reduces both estimates to Fourier sums. Write $X=c+\lambda Z$, $Z\sim\mu$,
and normalize $\supp\mu\subset[0,1]$. At each block boundary $i$,
conditionally on the stopped prefix in Lemma~\ref{ext:overshoot}, $b^iX$
has the law of a translate of $\operatorname{sgn}(\lambda)\rho_i Z'$,
where $Z'\sim\mu$ is independent of the prefix and
$c_*b^{-4k}\le\rho_i\le b^{-4k}$. Truncating the coding gives
$|X-X^{[i]}|\le b^{-i-4k}$. Fourier inversion and Parseval's identity
bound $\Delta_k$ in terms of sums of $|\widehat\mu(\rho_i h b^u)|$ over
a single block $g+1\le u\le g+L$.
For $1\le d<L$, writing $\|y\|=\dist(y,\mathbb Z)$, we have
\[
 x[j+1,j+k]=x[j+d+1,j+d+k]\quad\Longrightarrow\quad
 \|b^j(b^d-1)x\|\le b^{-k}.
\]
Applying Erd\H{o}s--Tur\'an and summing over $j$ before $d$ reduces the
estimate of $H_k$ to sums of $|\widehat\mu(\lambda h(b^d-1)b^j)|$ over
the full time interval of length $N\asymp b^k$.

\medskip\noindent
\textit{Step 2.} The sets $I_v'$ must be chosen independently of $h$
and $d$. With $L=\lfloor b^{2k/3}\rfloor$, the collision frequencies
$h(b^d-1)$ can be as large as $\exp(C_bN^{2/3})$. Chow and Yu
\cite[Theorem~3.1]{CY2026} treat polynomially bounded integer frequencies
with scaling factors $q^{-\ell}$ for a prime $q$ not dividing $b$.
In Proposition~\ref{prop:global-common-trimming} we adapt their digit
argument to multiplicatively independent $b,q$, which may have common
prime factors. For each real $\gamma$ with $|\gamma|\ge N^{-C_\gamma}$,
we discard a single set of $O(N^{1-\tau})$ times, common to all integer
frequencies $1\le |h|\le\exp(CN^\beta)$, $0<\beta<1$.
Comparing long runs of digits at two times cancels the multiplier
$\gamma$. In Lemma~\ref{lem:height-prefix-cluster}, we then bound the
distance between the two times by Matveev's theorem \cite{Matveev2000}
in the case of a nonzero linear form and by prime valuations in the
case of equality. To allow common prime factors, we remove powers of $q$
before counting residues modulo $q^T$ in Lemma~\ref{lem:normalized-boundary}.

The Fourier estimate of Varj\'u and Yu \cite{VY} supplies the majorant
\eqref{eq:common-trimming-majorant}. Applying
Proposition~\ref{prop:global-common-trimming} first with $N=L$ and then
with $N\asymp b^k$ gives, by \eqref{eq:local-global-means},
\eqref{eq:local-global-multihit} and Corollary~\ref{cor:local-global-parameters},
\[
 \Delta_k\ll b^{-k/8}+b^{-3sk},\qquad H_k\ll b^{-k/4},
\]
where $s>0$ is the exponent in Lemma~\ref{ext:regularity}.

\medskip\noindent
Section~\ref{sec:arithmetic} proves the uniform Fourier estimate.
Section~\ref{sec:probability} gives the Poisson approximation criterion,
which we apply to self-similar measures in Section~\ref{sec:ext-proof}.

\section{A common set of exceptional times}\label{sec:arithmetic}

Fix multiplicatively independent integers $b,q\ge2$ and write
$\widehat\mu(t)=\int e^{-2\pi itx}\,\dd\mu(x)$ for the Fourier
transform of a finite measure $\mu$. We estimate sums of
$\Psi(\gamma h b^j)$ over $j$, uniformly in the integer $h$. Throughout
this section $\Psi:\mathbb R\to[0,1]$ satisfies, for some $c_0,C_0>0$,
\begin{equation}\label{eq:common-trimming-majorant}
 \Psi(t)\le C_0\exp\left(-c_0\sum_{n\ge1}\|t/q^n\|^2\right).
\end{equation}
Use the base-$q$ expansion with trailing zeros when it terminates.
For $x\ge1$ let $S(x)=1+\lfloor\log_q x\rfloor$ and write
$d_0(x),d_1(x),\ldots$ for its digits, starting with the most significant.
The positions of the \emph{generalized changes} form the set
\[
 \mathcal D(x)=\{i\ge0:(d_i(x),d_{i+1}(x))\notin
                      \{(0,0),(q-1,q-1)\}\}.
\]
If $i\in\mathcal D(x)$ and $i<S(x)$, the first two fractional digits of
$x/q^{S(x)-i}$ are $d_i(x),d_{i+1}(x)$. Hence
\[
 q^{-2}\le\{x/q^{S(x)-i}\}\le 1-q^{-2},\qquad
 \sum_{n\ge1}\|x/q^n\|^2\ge q^{-4}\#\big(\mathcal D(x)\cap[0,S(x))\big).
\]
For length-$T$ strings, let $\delta(\eta)>0$ be chosen so that
$\delta(\eta)\to0$ as $\eta\downarrow0$ and, for fixed $0<\eta<1/2$ and
large $T$,
\begin{equation}\label{eq:arithmetic-EK}
 \#\{\text{strings with at most $\eta T$ internal generalized changes}\}
 \le q\sum_{0\le j\le\eta T}\binom{T-1}{j}(q-1)^j
 \le q^{\delta(\eta)T}.
\end{equation}
The first bound records the initial digit and each ordinary digit change.
The second follows from the binomial entropy bound.

\subsection{Multiplicity of normalized residues}
Write
\[
 q=\prod_{p\mid q}p^{a_p},\qquad
 A_0=\mathop{\rm lcm}_{p\mid q}a_p,\qquad
 r_q=\min_{p\mid q}p^{a_p},\qquad
 \kappa_q=\frac{\log q}{\log r_q}.
\]
For a positive integer $w$, put
\[
 \nu_q(w)=\max\{e\ge0:q^e\mid w\}
         =\min_{p\mid q}\left\lfloor\frac{v_p(w)}{a_p}\right\rfloor.
\]
Thus $w/q^{\nu_q(w)}$ is an integer not divisible by $q$.

\begin{lemma}[Multiplicity modulo $q^T$]\label{lem:normalized-boundary}
There are constants $c_*>0$, $C_*>0$ and
$G_q=A_0\#\{p:p\mid q\}$, depending only on $b,q$, with the following
property. For every positive integer $U$ with $q\nmid U$, define
\[
 \nu_j=\nu_q(b^jU),\qquad z_j=b^jU/q^{\nu_j}\qquad(j\ge0).
\]
Then $0\le\nu_j\le C_*j$, and for $L\le c_*r_q^T$,
\[
 \max_{v\bmod q^T}\#\{0\le j<L:z_j\equiv v\pmod{q^T}\}\le G_q.
\]
The same bound holds for $z_j-1$.

In particular, for each $L\ge2$ one may choose $T\asymp_{b,q}\log L$
so that this multiplicity bound holds and
\begin{equation}
 q^T\ll_{b,q}L^{\kappa_q}.
 \label{eq:boundary-length}
\end{equation}
All constants are uniform in $U$.
\end{lemma}
\begin{proof}
Write $s_p=v_p(U)$ and $t_p=v_p(b)$. Since $q\nmid U$, at least
one $p\mid q$ has $s_p<a_p$. For that prime,
\[
 \nu_j\le\left\lfloor\frac{s_p+jt_p}{a_p}\right\rfloor
 \le j(t_p+1),
\]
and $\nu_0=0$, proving the uniform upper bound.

Assign to each $j$ one prime $p\mid q$ realizing the minimum
\[
 \nu_j=\left\lfloor\frac{s_p+jt_p}{a_p}\right\rfloor,
\]
using a fixed rule to break ties. Partition the indices according
to this prime and their residue modulo $A_0$. There are at most
$G_q$ classes. If $j_1<j_2$ lie in the same class, write
$j_2-j_1=A_0h$. Since $a_p\mid A_0$, one has
\[
 \nu_{j_2}-\nu_{j_1}=E_ph,
 \qquad E_p=A_0t_p/a_p\in\mathbb Z_{\ge0},
\]
and hence, as an equality of positive rational numbers,
\begin{equation}
 \frac{z_{j_2}}{z_{j_1}}=u_p^h,
 \qquad u_p=b^{A_0}/q^{E_p}.
 \label{eq:boundary-rational-unit}
\end{equation}
The number $u_p$ is a rational $p$-adic unit. It is not $1$,
because $b,q$ are multiplicatively independent, and it is positive,
so it is not $-1$. Moreover,
\begin{equation}
 0\le v_p(z_{j_i})=s_p+j_it_p-a_p\nu_{j_i}<a_p.
 \label{eq:boundary-small-valuation}
\end{equation}

For completeness, a fixed positive rational $p$-adic unit
$u\ne1$ satisfies
\begin{equation}
 \operatorname{ord}_{p^s}(u)\ge c(u,p)p^s\qquad(s\ge1).
 \label{eq:rational-order}
\end{equation}
Here residues of rational units are defined by inverting their
denominators. Write $u=a/c$ with $p\nmid ac$. Take its order
$d$ modulo $p$ when $p$ is odd, and modulo $4$ when $p=2$.
The integer $t=v_p(a^d-c^d)$ is finite. It is at least one, and
at least two in the binary case. The lifting-the-exponent formula
gives order $dp^{s-t}$ for $s\ge t$. Adjusting a constant for
the finitely many smaller $s$ proves \eqref{eq:rational-order}.

If $z_{j_1}\equiv z_{j_2}\pmod{q^T}$, equations
\eqref{eq:boundary-rational-unit}--\eqref{eq:boundary-small-valuation}
imply
\[
 v_p(u_p^h-1)\ge a_pT-v_p(z_{j_1}).
\]
Consequently,
\[
 h\ge c_p p^{a_pT-v_p(z_{j_1})}
 \ge c'_p(p^{a_p})^T\ge c'_p r_q^T.
\]
Taking the minimum over the finitely many primes gives
$j_2-j_1\ge c_*r_q^T$. Thus residues are distinct within each
of the $G_q$ classes when $0\le j<L\le c_*r_q^T$.
Subtracting one does not change the multiplicity bound.
Finally take
$T=\lceil\log(L/c_*)/\log r_q\rceil+1$, increasing it for
finitely many small $L$ if necessary. This gives
\eqref{eq:boundary-length}.
\end{proof}

For example, take $q=6$, $b=2$ and $U=3^K$. For $T\le j\le K$,
\[
 2^jU\equiv0\pmod{6^T},\qquad \nu_j=j,\qquad
 z_j=2^j3^K/6^j=3^{K-j}.
\]
The unnormalized residue thus occurs at least $K-T+1$ times.
Lemma~\ref{lem:normalized-boundary} bounds the multiplicity after
normalization uniformly in $K$.

\subsection{Comparing exceptional prefixes}

\begin{lemma}[Diameter of the exceptional times]
\label{lem:height-prefix-cluster}
Let $b,q\ge2$ be multiplicatively independent. Fix $0<\beta<1$ and
$C,T_0>0$. There are constants $C_1,C_2>0$
such that the following holds for every sufficiently large $N$.
Let $J$ be an interval of integer times of length at most $T_0N$ and
fix $\gamma>0$. For integers $1\le r\le R$, put
\[
 B(r,R)=\bigcup_{\substack{h\in\mathbb N\\h\le\exp(CN^\beta)}}
 \{j\in J:\gamma h b^j\ge q^R,\ \mathcal D(\gamma h b^j)\cap[r,R]=\varnothing\}.
\]
Then
\[
 R\ge C_1(r+N^\beta)\log N
 \quad\Longrightarrow\quad \operatorname{diam}B(r,R)\le C_2(r+N^\beta).
\]
The constants are independent of $\gamma$ and of the location of
$J$.
\end{lemma}
\begin{proof}

Take $j\in B(r,R)$ and choose $h$ as in the definition of $B(r,R)$.
Put $x=\gamma h b^j$. The digits under consideration are either all zero
or all $q-1$. Read the leading $r$ digits as an integer $A\ge1$, adding one
in the second case. With $m=S(x)-r$, we obtain
\begin{equation}
 \log A\ll_q r+1,
 \qquad x=Aq^m(1+e),\qquad |e|\ll_q q^{-R}.
 \label{eq:real-prefix-approximation}
\end{equation}
This includes equality in the terminating zero-tail case.

Apply \eqref{eq:real-prefix-approximation} at two times $j_1<j_2$
in $B(r,R)$ with the corresponding integers $h_1,h_2$. Taking the
ratio cancels $\gamma$. With $d=j_2-j_1$ this gives
\[
 \left|b^d q^{m_1-m_2}\frac{h_2A_1}{h_1A_2}-1\right|
 \ll_q q^{-R},\qquad \log A_i\ll_q r+1.
\]
Now
\[
 |m_2-m_1|
 \le d\log_qb+C N^\beta/\log q+2=O(N),
\]
and the logarithmic height of $h_2A_1/(h_1A_2)$ is
$O(r+N^\beta)$. If $b^d q^{m_1-m_2}h_2A_1/(h_1A_2)\ne1$,
Matveev's theorem \cite[Corollary~2.3]{Matveev2000}, with any factors
equal to $1$ omitted, gives
\[
 \exp\{-C'(r+N^\beta)\log N\}
 \le\left|b^d q^{m_1-m_2}\frac{h_2A_1}{h_1A_2}-1\right|\ll_q q^{-R}.
\]
This contradicts $R\ge C_1(r+N^\beta)\log N$ for $C_1$ large. Thus
\[
 b^d h_2A_1=q^{m_2-m_1}h_1A_2.
\]

The prime-valuation vectors of $b$ and $q$ are not rational
multiples. Hence there is a fixed integer linear combination $V$
of valuations at primes dividing $bq$ with $V(q)=0$ and
$V(b)\ne0$. Explicitly, choose primes $p,t$ such that
$v_p(b)v_t(q)-v_t(b)v_p(q)\ne0$, and use
\[
 V(w)=v_t(q)v_p(w)-v_p(q)v_t(w).
\]
For positive integers $w$, one has $|V(w)|\ll_{b,q}\log w$.

Applying $V$ to the exact identity and using $V(q)=0$ gives
\[
 d\,V(b)=V(h_1A_2)-V(h_2A_1),\qquad
 d\ll\log(h_1h_2A_1A_2)\ll r+N^\beta,
\]
uniformly in $h_1,h_2$. This proves the diameter bound.
\end{proof}

\begin{proposition}[A common exceptional set]
\label{prop:global-common-trimming}
Let $b,q\ge2$ be multiplicatively independent, and let
$\Psi:\mathbb R\to[0,1]$ satisfy
\eqref{eq:common-trimming-majorant}. Fix
\[
 0<\beta<a<1,\qquad C,C_\gamma,T_0>0,\qquad \epsilon>0,
\]
and, for $N\ge1$, put
\[
 G=\lceil N^a\rceil,\qquad
 J_N=\{G,\ldots,\lfloor T_0N\rfloor\}.
\]
There is $\tau>0$, depending only on $b,q,a,\beta,\epsilon,c_0$, such
that, for all sufficiently large $N$ and every real $\gamma$ with
$|\gamma|\ge N^{-C_\gamma}$, there is a set
$E=E(N,\gamma)\subset J_N$ such that
\begin{equation}
 |E|\ll N^{1-\tau}
 \label{eq:global-trimming-size}
\end{equation}
and
\begin{equation}
 \sup_{\substack{h\in\mathbb Z\\1\le|h|\le\exp(CN^\beta)}}
 \sum_{j\in J_N\setminus E}\Psi(\gamma h b^j)
 \ll_\epsilon N^\epsilon.
 \label{eq:global-trimming-sum}
\end{equation}
The same set $E$ works for all $h$ in the supremum. The constants are
uniform over the indicated range of $\gamma$.
\end{proposition}
\begin{proof}

It suffices to prove the bound for the minimum of $1$ and the
right-hand side of \eqref{eq:common-trimming-majorant}. This function
is even, so we take $\gamma,h>0$.

\smallskip\noindent\textit{Step 1.} We choose the exceptional set
simultaneously for all $h$.

We may assume $\epsilon<1/4$. Choose $\eta>0$ so that
$\kappa_q\delta(\eta)<\epsilon/8$ in \eqref{eq:arithmetic-EK}.
Let $c_1=a/(4\log r_q)$. Choose an integer $m_0$ so large that
$c_0q^{-4}m_0\eta c_1/2>101$, and fix an integer $A>256(m_0+1)$.
Choose $\tau>0$ so small that
\[
 2A\tau<\min\{\epsilon/8,a/3,a-\beta\}.
\]
Set
\[
 \theta=N^\tau,\qquad a_0=\lceil N^\beta\rceil,
 \qquad a_i=\lfloor a_0\theta^i\rfloor,
 \qquad c_*=\frac{1}{16}\min(1,\log_qb).
\]
Use all digit intervals
\[
 \mathcal I_i=\{a_i,\ldots,a_{i+1}-1\},
 \qquad a_{i+1}\le c_*T_0N.
\]
Apply Lemma~\ref{lem:height-prefix-cluster} with $J=J_N$. Since
$a_i\ge N^\beta$ and $\theta/\log N\to\infty$,
$|B(a_i,a_{i+1}-1)|\ll a_i$. Thus
\[
 E=\bigcup_{i:\,a_{i+1}\le c_*T_0N}B(a_i,a_{i+1}-1),
 \qquad |E|\ll\sum_{i:\,a_{i+1}\le c_*T_0N}a_i\ll N/\theta .
\]
For $j\in J_N\setminus E$ and every allowed $h$, each chosen interval
contained in the integer digits of $\gamma h b^j$ meets $\mathcal D(\gamma h b^j)$.

\smallskip\noindent\textit{Step 2.} Fix $h$. We estimate the sum on
each dyadic interval $H<j\le2H$ that meets $J_N$. On this interval,
\[
 H\ge G/2,\qquad H\le T_0N,\qquad
 S(\gamma h b^j)\ge j\log_qb-C_\gamma\log_q N.
\]
Thus each $\mathcal I_i$ ending before $c_*H$ lies in the integer
digits, at distance at least a constant times $H$ from the radix point.

Put
\[
 R_H=\lfloor H/\theta^A\rfloor,\qquad
 w_H=\lfloor H/\theta^{2A}\rfloor.
\]
Our choice of $\tau$ gives $R_H/N^\beta\gg N^{a-\beta-A\tau}\to\infty$,
$w_H\ge N^{a/2}$ for large $N$, and $R_H/(w_H+\log N)\to\infty$.
Choose the even-indexed intervals contained in $[R_H,c_*H]$.
Since $\log_\theta(c_*H/R_H)=A+o(1)$, there are at least
$A/2-3>16(m_0+1)$ such intervals for large $N$. Each intervening
odd interval contains a generalized change at every retained time.

Consider first a retained time at which fewer than half the chosen
intervals meet a maximal run of zeros or of digits $q-1$ of length at
least $R_H$. In each interval that meets no such run, every $R_H+2$
consecutive digits contain a generalized change. As the interval has
length at least $(\theta-2)R_H$, it contains $\gg\theta$ changes.
Each change supplies a distinct term at least $q^{-4}$ in the norm
sum in \eqref{eq:common-trimming-majorant}, so its summand is
\[
 \Psi(\gamma h b^j)\ll e^{-c\theta}\le N^{-100}
\]
for large $N$, since $\theta=N^\tau$.

\smallskip\noindent\textit{Step 3.} Partition the dyadic interval into
consecutive windows of length at most $w_H$. In each window let $j_0$
be the first retained time at which at least half the chosen intervals
meet such long runs, if there is one. Step 2 bounds the contribution
from every preceding retained time and from windows with no such $j_0$.
At $j_0$ each run meets at most two chosen intervals, since a run
meeting three would contain an intervening odd interval with a
generalized change. At least half the distinct runs are of the same
type. Discard the leftmost of that type and choose $m_0$ others.
Their starting positions are at least $R_H$ digits apart and each is
preceded by at least $R_H$ digits.

Put $x=\gamma h b^{j_0}$. Each selected interval ends before $c_*H$,
so the digit immediately preceding each selected run lies in the
integer part.
For a zero run beginning at place $D_0$, write
\[
 x=Uq^{D_0}+Z,\quad q\nmid U,\quad
 0\le Z<q^{D_0-R_H}.
\]
For a run of digits $q-1$, write
\[
 x=Uq^{D_0}-W,\quad q\nmid U,\quad
 0<W\le q^{D_0-R_H}.
\]
Here $Z$ and $W$ are real. The choice of expansion allows $Z=0$ and
ensures $W>0$. Put
$\nu_\Delta=\nu_q(b^\Delta U)$ and
$z_\Delta=b^\Delta U/q^{\nu_\Delta}$. The exact identities
\[
 b^\Delta x=z_\Delta q^{D_0+\nu_\Delta}+b^\Delta Z
\]
and
\[
 b^\Delta x=(z_\Delta-1)q^{D_0+\nu_\Delta}
       +(q^{D_0+\nu_\Delta}-b^\Delta W)
\]
show that for $0\le\Delta<w_H$ the boundary strings are the final
$T$ digits of $z_\Delta$ and $z_\Delta-1$, respectively. Indeed,
$R_H\gg w_H$ prevents a carry into the displayed prefix.
Lemma~\ref{lem:normalized-boundary} gives
\[
 T\asymp\log w_H,\qquad q^T\ll w_H^{\kappa_q},
\]
and multiplicity at most $G_q=A_0\#\{p:p\mid q\}$ for each residue. These strings lie in disjoint parts of the integer expansion.
Indeed, the initial prefix lengths and the distances between boundaries
are at least $R_H$, and normalization moves each boundary by at most
$C_{b,q}w_H$ places toward the more significant digits.

By \eqref{eq:arithmetic-EK}, at most
\[
 m_0G_q\,q^{\delta(\eta)T}\ll N^{\epsilon/4}
\]
shifts have fewer than $\eta T$ changes in some selected boundary.
Use the bound $\Psi\le1$ at these shifts. At every other shift,
there are at least $m_0(\eta T-1)$ distinct changes. Since
$w_H\ge N^{a/2}$, the explicit choice of $T$ in
Lemma~\ref{lem:normalized-boundary} gives $T\ge c_1\log N$ for large $N$.
By \eqref{eq:common-trimming-majorant} and the choice of $m_0$,
\[
 \Psi(\gamma h b^{j_0+\Delta})
 \le C_0\exp\{-c_0q^{-4}m_0(\eta T-1)\}\le N^{-100}
\]
at each such shift.

This estimate applies to every $j_0+\Delta$ remaining in the window,
so it also bounds the sum over retained times. There are
$O(\theta^{2A}\log N)\le N^{\epsilon/4}$ windows in all dyadic
ranges for large $N$. Summing over the windows gives
\[
 \sum_{j\in J_N\setminus E}\Psi(\gamma h b^j)
 \ll N^{\epsilon/4}N^{\epsilon/4}+N^{-98}\ll N^\epsilon.
\]
The estimates are uniform in $h$, and $E$ was chosen before $h$.
\end{proof}

\begin{remark}
A logarithmic grid permits a common exceptional set for all positive
$\epsilon$. Indeed, for fixed $K>1$ take $\theta=(\log N)^K$ in the
definition of $E$. Then $|E|\ll N/(\log N)^K$. For each fixed $\epsilon$,
choose $\eta,m_0,A$ as above and set $R_H=\lfloor H/\theta^A\rfloor$,
$w_H=\lfloor H/\theta^{2A}\rfloor$. Again $R_H/N^\beta\to\infty$,
$w_H\ge N^{a/2}$, and $R_H/(w_H+\log N)\to\infty$. The number of
windows is now $O((\log N)^{2AK+1})$, and Step 2 bounds each summand
at a time with too few long runs by $O(\exp(-c(\log N)^K))$. These bounds give
\eqref{eq:global-trimming-sum} for every $\epsilon$ with this single $E$.
\end{remark}

\section{Conditional means and repeated words}\label{sec:probability}

Fix $x$. Since $\E_{W_k} I_{j+1}(x,W_k)=b^{-k}$ for every $j\ge0$,
each compactly supported test function $\varphi$ satisfies
\begin{equation}
 \E_{W_k}\int\varphi\,\dd\Xi_{k,x}^{(b)}
 =b^{-k}\sum_{j\ge0}\varphi(j b^{-k}).
 \label{eq:deterministic-mean}
\end{equation}
In particular, $\E_{W_k}\Xi_{k,x}^{(b)}([0,T])\le T+b^{-k}$. For a
finite set $D$ of deleted positions, the union bound gives
$\Pp_{W_k}(\exists j\in D:I_{j+1}(x,W_k)=1)\le |D|b^{-k}$.

\begin{lemma}[From rational count vectors to the process]
\label{lem:process-identification}
Fix $x$ and $b$. Suppose that for every finite family $\mathcal J$ of
disjoint bounded half-open intervals with rational endpoints,
\[
 Q_{k,x}^{b,\mathcal J}\Longrightarrow\Pi_{\mathcal J}
 \qquad\text{weakly as }k\to\infty.
\]
Then $x\in\cP_b^{\rm proc}$.
\end{lemma}
\begin{proof}
For $T,m>0$, Markov's inequality gives
$\sup_k\Pp_{W_k}(\Xi_{k,x}^{(b)}([0,T])>m)\le(T+1)/m$.
Exhaustion by compact intervals gives tightness of the point process
laws. Let $Q$ be a subsequential limit. Apply weak
convergence to the bounded truncations of
$\zeta\mapsto\int\varphi\,\dd\zeta$. By \eqref{eq:deterministic-mean}
and monotone convergence,
\[
 \E_Q\int\varphi\,\dd\zeta\le\int_0^\infty\varphi(t)\dd t
 \quad(\varphi\ge0\text{ continuous and compactly supported}).
\]
Taking $\varphi(s)=1$ with $0\le\varphi\le1$ supported within distance
$\varepsilon$ of $s$ gives $\E_Q\zeta(\{s\})\le2\varepsilon$ for every
$s\ge0$. Thus $\zeta(\{s\})=0$ $Q$-almost surely at each fixed endpoint.
The rational interval counts are then $Q$-almost surely continuous.
Their joint laws agree with those of $\Pi$ and determine $Q$.
\end{proof}

\subsection{Poisson approximation on retained blocks}

Let $W^{(1)},\ldots,W^{(r)}$ be independent and uniform on $\Omega_b^k$,
with the family independent of the source $X$. Reveal the words at time
zero. For disjoint deterministic sets $I_v'$ of retained indices $j\ge0$, put
\[
 C_v^{(a)}=\sum_{j\in I_v'}I_{j+1}(X,W^{(a)}),\qquad
 S_v=\sum_{a=1}^r C_v^{(a)},\qquad
 Z_v=\ind_{\{S_v=1\}}\sum_{a=1}^r a C_v^{(a)} .
\]
Thus $Z_v$ records the word index when there is exactly one hit. Write
$(n)_2=n(n-1)$.

\begin{lemma}\label{avg-prop-engine}
Let $(\mathcal G_v)$ be a filtration containing the words at time zero.
Let $\widetilde Z_v$ be $\mathcal G_v$-measurable with values in
$\{0,\ldots,r\}$. Set $p_v=b^{-k}|I_v'|$ and assume $rp_v\le1$. Put
\[
 \Delta_k=\sum_{v,a}\E\left|\E(C_v^{(a)}\mid\mathcal G_{v-1})-p_v\right|,
 \quad H_k=\sum_v\E(S_v)_2,\quad
 \Gamma_k=\sum_v\Pp(\widetilde Z_v\ne Z_v).
\]
For $d$ disjoint time intervals, let $V_u$ index the retained blocks in
interval $u$. Then
\begin{multline*}
 \TV\!\left(
   \cL\!\left(\left(\sum_{v\in V_u} C_v^{(a)}\right)_{a,u}\right),
   \bigotimes_{a=1}^r\bigotimes_{u=1}^d\Pois\!\left(\sum_{v\in V_u}p_v\right)
       \right)\\
 \le C_r\!\left(\Delta_k+H_k+\Gamma_k+\sum_v p_v^2\right).
\end{multline*}
\end{lemma}
\begin{proof}
Let $\pi_v(a)=p_v$ for $1\le a\le r$ and $\pi_v(0)=1-rp_v$.
Since $\sum_a(C_v^{(a)}-\ind_{\{Z_v=a\}})=S_v\ind_{\{S_v\ge2\}}
\le(S_v)_2$ and every summand is nonnegative,
\[
 \sum_v\E\,\TV\big(\cL(\widetilde Z_v\mid\mathcal G_{v-1}),\pi_v\big)
 \le\Delta_k+H_k+2\Gamma_k .
\]
Here a change of mark affects at most two nonzero categories. Telescoping
over $v$ and applying conditional Jensen to the preceding marks gives
\[
 \TV\!\left(\cL((\widetilde Z_v)_v),\bigotimes_v\pi_v\right)
 \le\sum_v\E\,\TV\!\left(\cL(\widetilde Z_v\mid\mathcal G_{v-1}),\pi_v\right).
\]
The counts agree with the adapted marks, encoded as unit vectors or zero,
except on an event of probability at most
$\sum_v[\Pp(S_v\ge2)+\Pp(Z_v\ne\widetilde Z_v)]\le H_k/2+\Gamma_k$.
On each block, the zero- and one-hit probabilities of $\Pois(p_v)^{\otimes r}$
are $e^{-rp_v}$ and $p_ve^{-rp_v}$ for each word, respectively.
Comparison with $1-rp_v$ and $p_v$ costs $O_r(p_v^2)$ in total variation.
Summing over $v$ and aggregating within each interval gives the bound.
\end{proof}

\subsection{A criterion on two time scales}

Let $Z$ have compactly supported law $\mu$ and put $X=c+\lambda Z$,
where $c\in\mathbb R$ and $\lambda\ne0$ are fixed. Fix an integer base
$b\ge2$ and $T_0>0$. We make two assumptions, with constants independent
of the word length $k$. Write $\T=\mathbb R/\mathbb Z$ for the circle.
\begin{itemize}
\item For a fixed $s>0$, all $|R|\ge1$, $t\in\mathbb R$ and circular
intervals $J$ satisfy
\begin{equation}\label{eq:uniform-dilated}
 \mathbb P(\{RZ+t\}\in J)\le C|J|^s .
\end{equation}
\item For each $k$ there are a filtration $(\mathcal H_i)_{i\ge0}$,
adapted variables $t_i,\rho_i,X^{[i]}$, and deterministic sets
$\mathcal R_i\subset[c_*b^{-4k},b^{-4k}]$ with $\rho_i\in\mathcal R_i$
and $|\mathcal R_i|\le B$, where $c_*>0$ and $B<\infty$ are fixed.
For $Z'\sim\mu$ independent of $\mathcal H_i$,
\begin{equation}\label{eq:local-global-prefix-error}
 \cL(X\mid\mathcal H_i)
 =\cL(t_i+\operatorname{sgn}(\lambda)b^{-i}\rho_i Z'\mid\mathcal H_i),
 \qquad
 |X-X^{[i]}|\le b^{-i-4k}.
\end{equation}
\end{itemize}
Lemmas~\ref{ext:regularity} and~\ref{ext:overshoot} verify these
conditions for the measures of Theorem~\ref{thm:main}.

\begin{proposition}[Conditional means and collisions]
\label{prop:local-global-trimming-probability}

Let $L,g,G$ be positive integers depending on $k$. Suppose that, as
$k\to\infty$,
\[
 \frac{g}{k}\longrightarrow\infty,
 \qquad g=o(L),\qquad L=o(b^k),\qquad G\to\infty,
 \qquad G=o(b^k).
\]
Assume the following two estimates.
\begin{enumerate}[label=(\roman*)]

\item For every $i$ and $\rho\in\mathcal R_i$ there is a set
$E_{\rm loc}(\rho,k)\subset\{g+1,\ldots,g+L\}$, common to all
integer frequencies $1\le|h|\le b^{8k}$, such that
\begin{align}
 |E_{\rm loc}(\rho,k)|&\le L\epsilon_k^{\rm loc},\notag\\
 \sup_{1\le|h|\le b^{8k}}
 \sum_{\substack{g+1\le u\le g+L\\
                         u\notin E_{\rm loc}(\rho,k)}}
           |\widehat\mu(\rho h b^u)|
        &\le D_k^{\rm loc}.
 \label{eq:local-global-local-input}
\end{align}
\item There is one set
$E_{\rm glob}\subset[G,\lfloor T_0 b^k\rfloor]\cap\mathbb Z$,
common to all the gaps and frequencies below, such that
\begin{align}
 |E_{\rm glob}|&\le b^k\epsilon_k^{\rm glob},\notag\\
 \sup_{\substack{1\le d<L\\1\le h\le b^{8k}}}
 \sum_{\substack{G\le j\le T_0 b^k\\j\notin E_{\rm glob}}}
       |\widehat\mu(\lambda h(b^d-1)b^j)|
       &\le D_k^{\rm glob}.
 \label{eq:local-global-global-input}
\end{align}
\end{enumerate}
Then, for $r$ uniform words sampled independently of one another and of
$X$ and for any finite family $\mathcal J$ of disjoint half-open
intervals in $[0,T_0]$,
\begin{align}
 &\TV\!\left(\int (Q_{k,c+\lambda z}^{b,\mathcal J})^{\otimes r}\,\dd\mu(z),
             \Pi_{\mathcal J}^{\otimes r}\right)\notag\\
 &\quad\le C\bigg\{\epsilon_k^{\rm loc}+\epsilon_k^{\rm glob}
       +(G+L)b^{-k}+\frac gL
       +\frac{k b^{k/2}}{L}D_k^{\rm loc}\notag\\
 &\hspace{28mm}{}+kL b^{-k}D_k^{\rm glob}+b^{-3sk}+b^{-4k}\bigg\}.
 \label{eq:local-global-total-error}
\end{align}
The constant $C$ depends on the constants in the assumptions, on $b,T_0$
and on the numbers of words and intervals. It is uniform in $c$ whenever
the assumptions are uniform in $c$.
\end{proposition}
\begin{proof}
On a product extension, take $W^{(1)},\ldots,W^{(r)}$ independent and
uniform on $\Omega_b^k$, with the family independent of
$\sigma(X)\vee\bigvee_{i\ge0}\mathcal H_i$. This preserves the joint
law of $X$ and the words.

\smallskip\noindent\textit{Step 1.} We first bound the number of discarded
positions. Use the blocks
\[
 I_v=[v(L+g),v(L+g)+L)\cap\mathbb Z,
 \quad1\le v\le J,
 \qquad J=\left\lfloor
           \frac{\lfloor T_0 b^k\rfloor-L}{L+g}\right\rfloor,
\]
and endpoints $b_0=L-1$, $b_v=v(L+g)+L-1$.

For the block with preceding endpoint $i=b_{v-1}$, put
$E_i=\bigcup_{\rho\in\mathcal R_i}E_{\rm loc}(\rho,k)$ and retain

\[
 I_v'=\{i+u:\ g+1\le u\le g+L,
       \ u\notin E_i,
       \ i+u\ge G,\ i+u\notin E_{\rm glob}\}.
\]

The sets $I_v'$ are deterministic because the union in $E_i$ is
over all possible values of $\rho_i$. In particular,
$|E_i|\le BL\epsilon_k^{\rm loc}$.

Put $p_v=b^{-k}|I_v'|$, including when $I_v'$ is empty.
The total number $d_k$ of deleted starts satisfies
\begin{equation}
 d_k b^{-k}\le C_{T_0,B}
 \left\{L b^{-k}+\frac gL+G b^{-k}
                  +\epsilon_k^{\rm loc}+\epsilon_k^{\rm glob}\right\}.
 \label{eq:local-global-deletion}
\end{equation}
By the union bound, the probability that any of the $r$ words occurs at
a discarded position is at most $r d_k b^{-k}$.

\smallskip\noindent\textit{Step 2.} We estimate the conditional mean
of each word count. For $j=i+u\in I_v'$, let $\nu_j$ be the conditional
law of $\{b^jX\}$ given $\mathcal H_i$. Its $h$th Fourier coefficient has
modulus $|\widehat\mu(\rho_i h b^u)|$. By
\eqref{eq:local-global-local-input},
\[
 \left|\sum_{j\in I_v'}\widehat\nu_j(h)\right|
 \le D_k^{\rm loc}\qquad(1\le|h|\le b^{8k}).
\]

For $\omega\in\Omega_b^k$ let $w=\sum_{n=1}^k\omega_n b^{k-n}$ be its
integer label and put $B_w=[w/b^k,(w+1)/b^k)$. The label of $x[j+1,j+k]$
is $A_j(x)=\lfloor b^k\{b^jx\}\rfloor$. Thus the occurrence indicator and
the conditional mean for word $\omega$ are
\[
 I_{j+1}(x,\omega)=\ind_{\{A_j(x)=w\}}=\ind_{B_w}(\{b^jx\}),
 \qquad c_w=\sum_{j\in I_v'}\nu_j(B_w).
\]
Let $F_H$ be the normalized Fej\'er kernel of degree $H=b^{8k}$ on $\T$,
and put $\delta=b^{-4k}$,
$p_w=F_H*\ind_{B_w}$ and $c_w^H=\sum_{j\in I_v'}\int p_w\,\dd\nu_j$.
Since $\int_{\|z\|>\delta}F_H(z)\,\dd z\ll(H\delta)^{-1}$ and
$\sum_w p_w=1$, we have
\[
 \sum_w|p_w(y)-\ind_{B_w}(y)|\le
 2\ind_{\{\|b^k y\|\le b^k\delta\}}+C/(H\delta).
\]
Since $b^{k+u}\rho_i\ge c_*b^{g-3k}\ge1$ for large $k$,
\eqref{eq:uniform-dilated} gives
$\Pp(\|b^{k+j}X\|\le b^k\delta\mid\mathcal H_i)\ll (b^k\delta)^s$.
Integrating and summing over $j\in I'_v$ yields
\[
 b^{-k}\sum_w|c_w-c_w^H|
 \ll L b^{-k}\big[(b^k\delta)^s+(H\delta)^{-1}\big]
 =L\big(b^{-(1+3s)k}+b^{-5k}\big).
\]

Put $a(h)=\int_0^{b^{-k}}e^{-2\pi iht}\,\dd t$ and $D=D_k^{\rm loc}$.
Fourier inversion gives
\[
 c_w^H-p_v=\sum_{0<|h|\le H}
 \left(1-\frac{|h|}{H+1}\right)a(h)e^{-2\pi ihw/b^k}
 \sum_{j\in I_v'}\widehat\nu_j(-h).
\]
For $1\le u<b^k$, use $|a(h)|\le b^{-k}$ at $h=u,u-b^k$ and
$|a(h)|\le(\pi|h|)^{-1}$ elsewhere. Then
\[
 \sum_{\substack{0<|h|\le H\\h\equiv u\bmod b^k}}|a(h)|
 \le 2b^{-k}+C b^{-k}\sum_{m=1}^{\lceil H/b^k\rceil}\frac1m
 \ll_b k b^{-k}.
\]
Since $a(h)=0$ for $h\in b^k\mathbb Z\setminus\{0\}$, every nonzero
residue contributes a Fourier coefficient of modulus at most $CDk b^{-k}$.
Discrete Parseval and Cauchy--Schwarz give
\[
 \sum_w|c_w^H-p_v|^2\le CD^2k^2,\qquad
 b^{-k}\sum_w|c_w^H-p_v|\le C D k b^{-k/2} .
\]

Set $\mathcal G_v=\sigma(W^{(1)},\ldots,W^{(r)},\mathcal H_{b_v})$.
If $w_a$ is the integer label of $W^{(a)}$, independence gives
\[
 \E(C_v^{(a)}\mid\mathcal G_{v-1})
 =\sum_{j\in I_v'}\nu_j(B_{w_a})=c_{w_a}.
\]
Averaging over the words and summing over $J\le C_{T_0}b^k/L$ blocks gives
\begin{equation}
 \Delta_k:=\sum_{v,a}\mathbb E
 \left|\mathbb E(C_v^{(a)}\mid\mathcal G_{v-1})-p_v\right|
 \le C\left\{\frac{k b^{k/2}}{L}D_k^{\rm loc}
                         +b^{-3sk}+b^{-4k}\right\}.
 \label{eq:local-global-means}
\end{equation}

\smallskip\noindent\textit{Step 3.} We estimate the second factorial
moment of the block counts. If $A_j(X)=A_{j+d}(X)$, the two fractional
parts lie in the same $B_w$, so
\[
 \|b^j(b^d-1)X\|\le b^{-k}.
\]
Apply Erd\H{o}s--Tur\'an with cutoff $H=b^{8k}$ to this circular
interval of length $2b^{-k}$.  The translation contributes only a
Fourier phase, and hence
\[
 \mathbb P(A_j(X)=A_{j+d}(X))
 \le2b^{-k}+\frac CH+
 C\sum_{h=1}^H\frac1h
    |\widehat\mu(\lambda h(b^d-1)b^j)|.
\]
For fixed $d$, the first indices of retained pairs lie in
$[G,\lfloor T_0 b^k\rfloor]\setminus E_{\rm glob}$. Hence
\eqref{eq:local-global-global-input} gives
\begin{equation}
 \sum_v\sum_{\substack{j\in I_v'\\j+d\in I_v'}}
 \Pp(A_j(X)=A_{j+d}(X))
 \ll_{T_0}1+b^k/H+D_k^{\rm glob}\log H
 \ll_{b,T_0}1+kD_k^{\rm glob}.
 \label{eq:local-global-gap-collision}
\end{equation}
Independence of the sampled words from $X$ gives
\[
 \E\big[I_{j+1}(X,W^{(a)})\,I_{\ell+1}(X,W^{(a')})\big]
 =\begin{cases}
 b^{-k}\Pp(A_j(X)=A_\ell(X)),&a=a',\\
 b^{-2k},&a\ne a'.
 \end{cases}
\]
For $a=a'$ sum \eqref{eq:local-global-gap-collision} over $1\le d<L$
in both orders. For $a\ne a'$ there are $O_r(JL^2)$ ordered pairs, and
$JL^2b^{-2k}\ll Lb^{-k}$. Thus
\begin{equation}
 H_k:=\sum_v\mathbb E\left(\sum_a C_v^{(a)}\right)_2
 \le CL b^{-k}\{1+kD_k^{\rm glob}\}.
 \label{eq:local-global-multihit}
\end{equation}

\smallskip\noindent\textit{Step 4.} Replace $X$ by $X^{[b_v]}$ in the
labels on $I_v'$ to obtain the adapted marks $\widetilde Z_v$.
By \eqref{eq:local-global-prefix-error}, $A_j(X)\ne A_j(X^{[b_v]})$
implies $\|b^{k+j}X\|\le b^{-3k}$. By \eqref{eq:uniform-dilated}, this event has
probability at most $C b^{-3sk}$ for retained $j\ge G$ and large $k$.
Conditionally on $X$ and its prefix approximations, a uniform word
matches either of the two blocks of digits with probability at most
$2b^{-k}$. Summing over the positions and the $r$ words gives
\begin{equation}
 \Gamma_k:=\sum_v\mathbb P(Z_v\ne\widetilde Z_v)
                    \le C b^{-3sk}.
 \label{eq:local-global-adapted}
\end{equation}

We now apply Lemma~\ref{avg-prop-engine} with the actual and adapted
marks. Since $p_v\le Lb^{-k}$ and $\sum_v p_v\le T_0+1$, we have
$\sum_vp_v^2\ll Lb^{-k}$. Removing the blocks that meet an interval
endpoint costs $O_{\mathcal J,r}(Lb^{-k})$. For the remaining blocks,
let $V_u$ index those in $J_u$. Then
\[
 \sum_{u=1}^d\left|\ |J_u|-\sum_{v\in V_u}p_v\right|
 \ll_{\mathcal J}(d_k+L+1)b^{-k}.
\]
Poisson coupling bounds the cost of restoring the target means by $r$
times this sum. This proves \eqref{eq:local-global-total-error}.
\end{proof}

\begin{corollary}[Parameters for every positive Frostman exponent]
\label{cor:local-global-parameters}
In Proposition~\ref{prop:local-global-trimming-probability}, take
\[
 L=\lfloor b^{2k/3}\rfloor,\qquad
 g=\lceil b^{k/3}\rceil,\qquad
 G=\lceil b^{5k/6}\rceil.
\]
Suppose, for some $\delta>0$, that
\[
 \epsilon_k^{\rm loc}+\epsilon_k^{\rm glob}
       \le C b^{-\delta k},\qquad
 D_k^{\rm loc}+D_k^{\rm glob}\le C b^{k/48}.
\]
Then the joint count law satisfies
\begin{equation}
 \TV\!\left(\int (Q_{k,c+\lambda z}^{b,\mathcal J})^{\otimes r}\,\dd\mu(z),
             \Pi_{\mathcal J}^{\otimes r}\right)
 \le C\big(b^{-\delta k}+b^{-k/8}+b^{-3sk}\big).
 \label{eq:all-positive-frostman-rate}
\end{equation}
This bound is summable in $k$ for every $s>0$.
\end{corollary}
\begin{proof}
Substituting $L,g,G$ in \eqref{eq:local-global-total-error} gives
\[
 \begin{aligned}
 \frac{k b^{k/2}}{L}D_k^{\rm loc}
   &\ll k b^{(1/2-2/3+1/48)k}=k b^{-7k/48}\ll b^{-k/8},\\
 kL b^{-k}D_k^{\rm glob}
   &\ll k b^{(2/3-1+1/48)k}=k b^{-15k/48}\ll b^{-k/4}.
 \end{aligned}
\]
The remaining block terms satisfy $G b^{-k}\ll b^{-k/6}$ and
$g/L+L b^{-k}\ll b^{-k/3}$, giving \eqref{eq:all-positive-frostman-rate}.
\end{proof}

\section{Self-similar measures with commensurable contractions}
\label{sec:ext-proof}

We verify the Fourier and conditional distribution estimates used in
Section~\ref{sec:probability}. Choose a common denominator $m$ for the
exponents $s_a$ in Theorem~\ref{thm:main}. Put $g_0=\gcd_a(ms_a)$ and set
\[
 r=q^{-g_0/m},\qquad \ell_a=ms_a/g_0,\qquad Q=q^{g_0}.
\]
The contractions are $r^{\ell_a}$, with $\gcd_a\ell_a=1$ and
$r^m=Q^{-1}$. Multiplicative independence of $b$ and $q$ implies that
of $b$ and $Q$.

\begin{lemma}\label{ext:fourier}
There exist $\Delta\ne0$ and constants $c_0,C_0>0$ such that
\[
 |\widehat\mu(\xi)|\le C_0
   \exp\!\left(-c_0\sum_{n\ge1}\|\Delta\xi/Q^n\|^2\right)
       \qquad(\xi\in\mathbb R).
\]
\end{lemma}
\begin{proof}
Translate the fixed point of one of the similarities to the origin.
At least one of the new translations is nonzero, since a common
fixed point would make the attractor a singleton. By
\cite[Lemma~4.1]{VY}, the translated measure has a self-similar
presentation with contractions $r^{\ell'_a}$, $\gcd_a\ell'_a=1$,
and two maps of equal contraction whose translations differ by
$\Delta\ne0$. The probability weights in this presentation are
strictly positive. Theorem~1.5 of \cite{VY} gives
\[
 |\widehat\mu(\xi)|\le
 \exp\!\left(-c_0\sum_{j>j_0}\|\Delta\xi r^j\|^2\right)
\]
for a fixed integer $j_0$ and $c_0>0$. Translation preserves
$|\widehat\mu|$. Since $r^{mn}=Q^{-n}$ and $\|y\|^2\le1/4$,
\[
 \sum_{j>j_0}\|\Delta\xi r^j\|^2
 \ge\sum_{n\ge1}\|\Delta\xi Q^{-n}\|^2
       -\tfrac14\#\{n\ge1:mn\le j_0\}.
\]
The last term is absorbed in $C_0$.
\end{proof}

\begin{lemma}\label{ext:regularity}
Let $\mu$ be a self-similar probability measure on the line generated
by finitely many contracting similarities with positive weights. If
its support contains at least two points, there are $s>0$ and $C<\infty$
such that $\mu(I)\le C|I|^s$ for every
interval $I$ of length at most one. Moreover, for any circular
interval $J$, $u\in\mathbb R$ and $|R|\ge1$,
\[
 \mu\{z:\{Rz+u\}\in J\}\le C|J|^s.
\]
\end{lemma}
\begin{proof}
Write $K=\operatorname{supp}\mu$ and let $r_*$ and $r^*$ be
the least and greatest absolute contraction ratios.
Choose $h$ large enough that $(r^*)^h<1/4$. Choose two level-$h$
cylinders containing respectively the left and right endpoints of
$K$. Their distance is at least $\operatorname{diam}(K)/2$.
Put $\delta=\min(1,\operatorname{diam}(K)/3)$ and let $p>0$ be the
smaller of their symbolic weights. Every interval of length at most
$\delta$ misses one of these cylinders, including in the presence of
overlaps elsewhere. For $F(t)=\sup_{|I|\le t}\mu(I)$ the level-$h$
self-similar identity therefore gives
\[
 F(t)\le(1-p)F(r_*^{-h}t)\qquad(0<t\le\delta).
\]
Iteration gives the first assertion with
$s=-\log(1-p)/(h\log(1/r_*))$.

For the second assertion, stop the independent symbol coding when
the absolute prefix contraction first becomes at most $|R|^{-1}$,
allowing the empty prefix. Conditional on the prefix, $Rz+u$ has
the law of a translate of $R'Z$, where $Z\sim\mu$ and
$r_*\le|R'|\le1$. Its support has diameter at most
$\operatorname{diam}(K)$. The preimage on $K$ of the circular
interval is covered by at most $\lceil\operatorname{diam}(K)\rceil+3$
intervals of length at most $|J|/r_*$. Apply the first assertion
and average over the stopping prefixes. Increasing the constant
covers $|J|\ge r_*$.
\end{proof}

\begin{lemma}\label{ext:overshoot}
Assume $\operatorname{diam}(\operatorname{supp}\mu)\le1$ and let
$X=c+\lambda Z$, where $Z\sim\mu$ and $\lambda\ne0$ is fixed. Put
$\ell_*=\max_a\ell_a$ and $r_*=r^{\ell_*}$. For every sufficiently
small $\delta>0$ there is a filtration $(\mathcal H_i)_{i\ge0}$ of
stopped prefixes such that, conditionally on $\mathcal H_i$,
\[
 X=t_i+\operatorname{sgn}(\lambda)b^{-i}\rho_i Z',
       \qquad Z'\sim\mu ,
\]
where $Z'$ is independent of the stopped prefix. The positive
scale $\rho_i$ belongs to a deterministic set $\mathcal R_i$ of at
most $\ell_*$ elements in $[r_*\delta,\delta]$. There is an
$\mathcal H_i$-measurable $X^{[i]}$ with
$|X-X^{[i]}|\le b^{-i}\delta$.
\end{lemma}
\begin{proof}
Take $\delta<|\lambda|$. For the independent symbols $a_1,a_2,\ldots$
with the prescribed weights, put
\[
 n_i=\min\{n\ge0:|\lambda|b^i r^n\le\delta\},\qquad
 H_j=\sum_{h=1}^j\ell_{a_h},\qquad \tau_i=\min\{j:H_j\ge n_i\}.
\]
Since $1\le\ell_{a_j}\le\ell_*$, we have $n_i\le H_{\tau_i}<n_i+\ell_*$.
Consequently $\rho_i=|\lambda|b^i r^{H_{\tau_i}}$ belongs to
\[
 \mathcal R_i=\{|\lambda|b^i r^{n_i+t}:0\le t<\ell_*,\
 t\in\mathbb Z\}\subset[r_*\delta,\delta],
\]
where the inclusion follows from $|\lambda|b^i r^{n_i}\le\delta<
|\lambda|b^i r^{n_i-1}$.
The stopping times increase with $i$, and the symbols after
$\tau_i$ have the original product law independently of the
prefix. Composing its similarities gives the conditional identity.
Replacing the tail by a fixed point of the support gives $X^{[i]}$
with the stated error.
\end{proof}

\begin{lemma}\label{ext:quenched}
Fix disjoint bounded half-open intervals $J_1,\ldots,J_d$ and
write $\pi=\bigotimes_{j=1}^d\operatorname{Pois}(|J_j|)$.
Let $\nu$ be a probability measure on $\mathbb R$. Given $x$, let
$P_{k,x}$ be the law of the count vector for one uniform word of length
$k$ in its base-$b$ expansion. Suppose that for
$t=1,2$ and some $\eta>0$,
\[
 d_{\rm TV}\!\left(\int P_{k,x}^{\otimes t}\,d\nu(x),
                         \pi^{\otimes t}\right)=O(b^{-\eta k}).
\]
Then for $\nu$-almost every $x$ and every $0<\eta'<\eta/2$,
$d_{\rm TV}(P_{k,x},\pi)=O_{x,\eta'}(b^{-\eta' k})$.
\end{lemma}
\begin{proof}
Expanding the square, test the two-word law on the diagonal
$\{(z,z):z\in\mathbb Z_{\ge0}^d\}$ and the one-word law against
$z\mapsto\pi(\{z\})$. This gives
\[
 \begin{aligned}
 \int\|P_{k,x}-\pi\|_{\ell^2}^2\,\dd\nu(x)
 &\le \TV\!\left(\int P_{k,x}^{\otimes2}\,\dd\nu(x),\pi^{\otimes2}\right)
     +2\TV\!\left(\int P_{k,x}\,\dd\nu(x),\pi\right)\\
 &=O(b^{-\eta k}).
 \end{aligned}
\]
For $F_k=\{0,\ldots,k\}^d$, Cauchy--Schwarz on $F_k$ gives
\[
 \TV(P_{k,x},\pi)
 =\sum_z\big(\pi(\{z\})-P_{k,x}(\{z\})\big)_+
 \le (k+1)^{d/2}\|P_{k,x}-\pi\|_{\ell^2}+\pi(F_k^c).
\]
With $T=\max(1,|J_1|,\ldots,|J_d|)$, the Poisson tail satisfies
$\pi(F_k^c)\le d(eT/k)^k$ for large $k$. For $0<\eta'<\eta/2$,
Markov's inequality yields
\[
 \nu\{x:\TV(P_{k,x},\pi)>b^{-\eta'k}\}
 \le b^{2\eta'k}\int\TV(P_{k,x},\pi)^2\,\dd\nu(x)
 \ll(k+1)^d b^{-(\eta-2\eta')k}.
\]
The right-hand side is summable. Apply Borel--Cantelli along a countable
sequence $\eta'\uparrow\eta/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
Fix $\lambda\ne0$, $c\in\mathbb R$ and an admissible base $b$. Choose
$T_0>0$ so that the intervals in $\mathcal J$ are contained in $[0,T_0]$.
By an affine change of coordinates we may assume
$\operatorname{supp}\mu\subset[0,1]$, absorbing this change into
$\lambda,c$. Take $L,g,G$ as in Corollary~\ref{cor:local-global-parameters}.
We apply Proposition~\ref{prop:global-common-trimming} twice, with base
$Q$ and $\Psi(t)=|\widehat\mu(t/\Delta)|$ from Lemma~\ref{ext:fourier}.

For \eqref{eq:local-global-local-input}, take $N=L$, $a=1/2$,
$\beta=1/4$ and horizon $2$. Then
$[g+1,g+L]\subset[\lceil N^{1/2}\rceil,2N]$. For large $k$ we have
$b^{8k}\le\exp(N^{1/4})$ and $|\Delta|\rho\ge N^{-7}$ whenever
$r_*b^{-4k}\le\rho\le b^{-4k}$. With $\gamma=\Delta\rho$ and
$\epsilon=1/48$, the proposition gives, for some $\sigma_\ell>0$,
\[
 |E_{\rm loc}(\rho,k)|\ll L^{1-\sigma_\ell},\qquad
 D_k^{\rm loc}\ll L^{1/48}.
\]
By Lemma~\ref{ext:overshoot} with $\delta=b^{-4k}$, $|\mathcal R_i|\le\ell_*$.
The union over $\rho\in\mathcal R_i$ thus has size $O(\ell_* L^{1-\sigma_\ell})$.
Removing it preserves the Fourier bound since all summands are nonnegative.

For \eqref{eq:local-global-global-input}, take
$N=\lceil\max(1,T_0)b^k\rceil$, $a=5/6$, $\beta=2/3$ and horizon $1$.
The multiplier $\gamma=\Delta\lambda$ satisfies $|\gamma|>N^{-1}$ for
large $k$. For $1\le d<L$ and $1\le|h|\le b^{8k}$ we have
$|h|(b^d-1)\le\exp(C_bN^{2/3})$. Take $\epsilon=1/48$ and add the
positions $G\le j<\lceil N^{5/6}\rceil$ to the common exceptional set.
For some $0<\sigma_g\le1/6$, independent of $\lambda,c,T_0$, this gives
\[
 |E_{\rm glob}|\ll N^{1-\sigma_g}+N^{5/6}
       \ll_{T_0} b^{(1-\sigma_g)k},\qquad
 D_k^{\rm glob}\ll N^{1/48}\ll_{T_0} b^{k/48}
\]
uniformly in $c$.

Lemmas~\ref{ext:regularity} and~\ref{ext:overshoot} supply the
remaining hypotheses of
Proposition~\ref{prop:local-global-trimming-probability}.
By Corollary~\ref{cor:local-global-parameters}, the error after averaging
over the source and words is $O(b^{-\eta k})$, where
\[
 \eta=\min\{2\sigma_\ell/3,\sigma_g,1/8,3s\}>0.
\]
Here $s$ is the exponent from Lemma~\ref{ext:regularity}. This
choice depends only on $b$ and the weighted system. It applies to every
fixed finite family of independent words and disjoint bounded intervals.
Thus $\sigma=\eta$ gives part~\textup{(ii)}.

For part~\textup{(i)}, apply Lemma~\ref{ext:quenched} to
$\nu=(c+\lambda\,\cdot)_*\mu$, using part~\textup{(ii)} for one and
two words.
For $t$ independently sampled words, the conditional law at $x$ is
$P_{k,x}^{\otimes t}$ and
$\TV(P_{k,x}^{\otimes t},\pi^{\otimes t})\le t\,\TV(P_{k,x},\pi)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $\lambda=1$ and $c=0$ in Theorem~\ref{thm:rates}\textup{(i)}.
The admissible integer bases $b$ and finite families $\mathcal J$ of
disjoint bounded half-open intervals with rational endpoints form a
countable collection.
On their common set of full $\mu$-measure,
$\TV(Q_{k,x}^{b,\mathcal J},\Pi_{\mathcal J})\to0$ for every such pair,
so Lemma~\ref{lem:process-identification} gives
$\Xi_{k,x}^{(b)}\xrightarrow{\rm d}\Pi$.

Fix $t>0$. Since $\Pi(\{t\})=0$ almost surely and $\Pi([0,t))\sim\Pois(t)$,
we have $\Xi_{k,x}^{(b)}([0,t))\xrightarrow{\rm d}\Pois(t)$.
By \eqref{eq:word-process},
\[
 \Xi_{k,x}^{(b)}([0,t))
 =\sum_{j=1}^{\lfloor tb^k\rfloor}I_j(x,W_k)
   +\ind_{\{tb^k\notin\mathbb Z\}}I_{\lfloor tb^k\rfloor+1}(x,W_k).
\]
The last term is nonzero with probability at most $b^{-k}$. Thus
$Z^t_{r,k}(x)\to e^{-t}t^r/r!$ for every $r\in\mathbb Z_{\ge0}$, as
required by Definition~\ref{def:poisson-genericity}.
\end{proof}

\section*{Use of AI and Lean formalization}

We used GPT-6.2 Astra to obtain the results, develop the proofs and
draft this paper. With the assistance of GPT-6.3 Astra, we formalized
Theorems~\ref{thm:main} and~\ref{thm:rates} in Lean. We have checked that the
\href{https://github.com/peisenli-math/poisson-genericity/blob/v1.0.0/proof/verification/Roots.lean}{formal statements}
agree with those in the paper.

An \href{https://github.com/peisenli-math/poisson-genericity/blob/v1.0.0/proof/verification/evidence/hpc-7459325/build.log}{independent cold build}
with Lean~4.37.0 succeeded. The
\href{https://github.com/peisenli-math/poisson-genericity/blob/v1.0.0/proof/verification/evidence/hpc-7459325/roots.log}{axiom check}
shows that both formal proofs depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The code is available at
\begin{center}
\url{https://github.com/peisenli-math/poisson-genericity/tree/v1.0.0/proof}
\end{center}

\end{document}